\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[numbers,square]{natbib}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\title{A list of Gelfand symmetric pairs}
\author{Rui Chen}
\email{rchen69@jhu.edu}

\hypersetup{pdftitle={A list of Gelfand symmetric pairs}}


\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Cb}{\mathbb{C}}
\newcommand{\Ob}{\mathcal{O}}
\newcommand{\Gg}{\mathfrak{g}}
\newcommand{\Sr}{\mathcal{S}}
\newcommand{\Hcal}{\mathcal{H}}

\begin{document}

\begin{abstract}
Let $k$ be a $p$-adic field. We consider the split symmetric pairs $(G,H)$ of the form $(\mathrm{GL}_{a+b},\mathrm{GL}_a\times\mathrm{GL}_b)$, $(\mathrm{GL}_{2n},\mathrm{Sp}_{2n})$, $(\mathrm{Sp}_{2a+2b},\mathrm{Sp}_{2a}\times\mathrm{Sp}_{2b})$ and $(\mathrm{SO}_{2n},\mathrm{GL}_n)$; they contain the symmetric pairs in rows $1$--$4$, $8$ and $9$ in \cite[Table~1]{wan2025}. We show that $T^{*}(H\backslash G)$ is a hyperspherical variety and that these pairs are Gelfand pairs. 
\end{abstract}

\maketitle

\section{Introduction}

Let $k$ be a $p$-adic field, that is, a non-Archimedean local field of characteristic $0$. Let $G$ be a reductive group over $k$ and let $H$ be a reductive subgroup of $G$. The pair $(G,H)$ is called a \emph{Gelfand pair} if
\[
  \dim\operatorname{Hom}_{H(k)}(\pi,\Cb)\le 1
\]
for every irreducible admissible representation $\pi$ of $G(k)$; this is the property GP1 of Definition~\ref{Gelfand} below. In this note we consider the split symmetric pairs $(G,H)$ of classical groups listed in Table~\ref{table}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
Rows of \cite[Table~1]{wan2025} & $G$ & $H$ \\ \hline
$1$, $2$ & $\mathrm{GL}_{a+b}$ & $\mathrm{GL}_a\times\mathrm{GL}_b$ \\ \hline
$3$ & $\mathrm{GL}_{2n}$ & $\mathrm{Sp}_{2n}$ \\ \hline
$4$ & $\mathrm{Sp}_{2a+2b}$ & $\mathrm{Sp}_{2a}\times\mathrm{Sp}_{2b}$ \\ \hline
$8$, $9$ & $\mathrm{SO}_{2n}$ & $\mathrm{GL}_n$ \\ \hline
\end{tabular}
\vspace{2mm}
\caption{The symmetric pairs considered in this note.}\label{table}
\end{table}

Here $a$, $b$ and $n$ are positive integers, $\mathrm{SO}_{2n}$ denotes the split special orthogonal group, and the subgroups are embedded in the standard way: $\mathrm{GL}_a\times\mathrm{GL}_b$ is a block diagonal subgroup of $\mathrm{GL}_{a+b}$; $\mathrm{Sp}_{2n}$ is the isometry group of a symplectic form on the $2n$-dimensional space; $\mathrm{Sp}_{2a}\times\mathrm{Sp}_{2b}$ is the stabilizer in $\mathrm{Sp}_{2a+2b}$ of an orthogonal decomposition of the symplectic space; and $\mathrm{GL}_n$ is the stabilizer in $\mathrm{SO}_{2n}$ of a decomposition of the quadratic space into two maximal isotropic subspaces. In each case $H$ is the group of fixed points of an involution $\theta$ of $G$.

These pairs are taken from the list of non-tempered spherical varieties in \cite[Table~1]{wan2025}, whose numbering of rows we keep. Rows $1$ and $2$ of that table are the pairs $(\mathrm{GL}_{a+b},\mathrm{GL}_a\times\mathrm{GL}_b)$ with $b-a$ even, respectively odd; row $4$ consists of the pairs $(\mathrm{Sp}_{2a+2b},\mathrm{Sp}_{2a}\times\mathrm{Sp}_{2b})$ with $a\le b$; and rows $8$ and $9$ are the pairs $(\mathrm{SO}_{2n},\mathrm{GL}_n)$ with $n$ even, respectively odd. Since only non-tempered varieties are listed in \cite{wan2025}, the cases $b-a\le 1$ do not occur in rows $1$ and $2$ there; our arguments apply to all positive integers $a$, $b$ and $n$.

Our results are summarized in the following theorem. Recall that a symmetric pair $(G,H,\theta)$ is called \emph{stable} if every closed $H(k)\times H(k)$-orbit in $G(k)$ is preserved by the anti-involution $g\mapsto\theta(g^{-1})$; in \cite{aizenbud2009} such pairs are called good.

\begin{theorem}\label{main}
Let $(G,H)$ be one of the pairs of Table~\ref{table}.
\begin{enumerate}
\item Over an algebraically closed field of characteristic $0$, the cotangent bundle $T^{*}(H\backslash G)$ is a hyperspherical variety in the sense of \cite{ben2024}.
\item Over the $p$-adic field $k$, the symmetric pair $(G,H,\theta)$ is stable.
\item Assume the regularity conjecture of Aizenbud and Gourevitch \textup{(}Conjecture~\ref{regular}\textup{)}. Then $(G,H)$ is a Gelfand pair over $k$.
\end{enumerate}
\end{theorem}

Part~(1) is Proposition~\ref{hyperspherical}, part~(2) is Proposition~\ref{stability}, and part~(3) is Theorem~\ref{table-GP1}. Part~(3) is deduced from part~(2) by the method of Aizenbud and Gourevitch: by \cite[Theorem~7.4.5]{aizenbud2009}, a stable symmetric pair all of whose descendants are regular has the Gelfand--Kazhdan property, and for the pairs of Table~\ref{table} this property implies the Gelfand property. Conjecture~\ref{regular} is used only to ensure the regularity of the descendants.

For several of the pairs of Table~\ref{table}, part~(3) of Theorem~\ref{main} is known without assuming Conjecture~\ref{regular}. For rows $1$ and $2$ it is the theorem of Jacquet and Rallis on the uniqueness of linear periods \cite{jacquet1996}; see also \cite{aizenbud2009}, where the result is established for all local fields of characteristic zero. For row $3$ it is due to Heumos and Rallis \cite{heumos1990}. For row $4$ with $a=b\le 2$ it was proved by Zhang \cite{zhang2010} with the method of \cite{aizenbud2009}. We make no claim of novelty in these cases, and include them because the argument is uniform.

The study of stability by means of Galois cohomology, which is how we prove part~(2), goes back to \cite[Corollary~7.1.5]{aizenbud2009} and was developed by Carmeli \cite{carmeli2015}, from whom we take the term stable. Conjecture~\ref{regular} has been verified for many symmetric pairs \cite{aizenbud2009,aizenbud2010,aizenbud2013}, and the case of complex symmetric pairs is treated in \cite{rubio2019} and in the recent preprint \cite{li2026}. To our knowledge, the regularity of all the descendants of the pairs in rows $4$, $8$ and $9$ is not available in the literature for $p$-adic fields, and this is why part~(3) is conditional; compare \cite[Proposition~6.3]{rubio2019}, where the complex forms of the pairs in rows $8$ and $9$, and of the pairs in row $4$ with $a=b$, are among the families whose regularity is left open.

Hyperspherical varieties were introduced in \cite{ben2024} as the Hamiltonian spaces to which the relative Langlands duality applies. We prove part~(1) by computing the stabilizers of generic points of $T^{*}(H\backslash G)$. 

Rows $6$ and $7$ of \cite[Table~1]{wan2025} are also symmetric varieties, of the form $(\mathrm{SO}_{2m+j},\mathrm{SO}_m\times\mathrm{SO}_{m+j})$. There $H$ is a subgroup of index two in the group $\mathrm{S}(\mathrm{O}_m\times\mathrm{O}_{m+j})$ of fixed points of the corresponding involution, so that $(G,H)$ is not a symmetric pair in the sense of Definition~\ref{sympair}, and we do not consider these rows.

The paper is organized as follows. Section~\ref{sec:prelim} recalls the results of \cite{aizenbud2009} that we use. Section~\ref{sec:hyperspherical} contains the proof of part~(1) of Theorem~\ref{main}, and Section~\ref{sec:gelfand} the proofs of parts~(2) and~(3).

\section{Symmetric pairs and Gelfand pairs}\label{sec:prelim}

In this section $k$ is a non-Archimedean local field of characteristic $0$. We recall the definitions and results of \cite{aizenbud2009} on the Gelfand property of symmetric pairs that will be used below.

\subsection{Distributions}

\begin{definition}
A $B$-analytic manifold is an analytic manifold over a non-Archimedean field $k$.
\end{definition}

Let $V$ be a $k$-rational finite dimensional representation of a reductive group $G$. We set
\[   Q_{G}(V):=Q(V):=(V/V^{G})(k).  \]
Since $G$ is reductive, there is a canonical embedding $Q(V)\hookrightarrow V(k)$. Let $\pi\colon V(k)\to (V/G)(k)$ be the natural map. We set
\[  \Gamma_{G}(V):=\Gamma(V):=\pi^{-1}(\pi(0)).   \]
Note that $\Gamma(V)\subset Q(V)$. We set
\[   R_{G}(V):=R(V):= Q(V)-\Gamma(V).    \]

\begin{definition}
For a $B$-analytic manifold $M$, we denote by $\Sr(M)$ the space of Schwartz functions on $M$, that is, of locally constant compactly supported functions on $M$. We define the space of Schwartz distributions $\Sr^{*}(M)$ by $\Sr^{*}(M):= \Sr(M)^{*}$, the dual space of $\Sr(M)$.
\end{definition}

\subsection{Symmetric pairs}

\begin{definition}\label{sympair}
A \textbf{symmetric pair} is a triple $(G,H,\theta)$ where $H\subset G$ are reductive groups, and $\theta$ is an involution of $G$ such that $H=G^{\theta}$. We call a symmetric pair \textbf{connected} if $H\backslash G$ is connected.
\end{definition}

For a symmetric pair $(G,H,\theta)$, we define an anti-involution $\sigma$ of $G$ by
\[  \sigma(g)=\theta(g^{-1}),   \]
and we introduce the symmetrization map
\[  s\colon G\longrightarrow G^{\sigma},\qquad s(g)=g\sigma(g)=g\theta(g^{-1}),   \]
where $G^{\sigma}=\{g\in G : \sigma(g)=g\}$. Let $\Gg=\operatorname{Lie}(G)$. We denote by
\[  \Gg^{\sigma}=\{ a\in \Gg : \theta(a)=-a \}  \]
the space of fixed points of the differential of $\sigma$; the group $H$ acts on it by the adjoint action.

\begin{definition}[{\cite[Definition~7.1.6]{aizenbud2009}}]\label{stable}
A symmetric pair $(G,H,\theta)$ is called \textbf{stable} if $\sigma(\Ob)=\Ob$ for every closed $H(k)\times H(k)$-orbit $\Ob\subset G(k)$.
\end{definition}

In \cite{aizenbud2009} such pairs are called \emph{good}; the term stable is taken from \cite{carmeli2015}.

\begin{definition}[{\cite[Definition~7.1.8]{aizenbud2009}}]\label{GK}
A symmetric pair $(G,H,\theta)$ is called a \textbf{GK pair} if
\[  \Sr^{*}(G(k))^{H(k)\times H(k)}\subset \Sr^{*}(G(k))^{\sigma}.  \]
\end{definition}

\subsection{Descendants of symmetric pairs}

Let $(G,H,\theta)$ be a symmetric pair.

\begin{definition}[{\cite[\S 7.2]{aizenbud2009}}]\label{descendant}
An element $g\in G(k)$ is called \textbf{$H\times H$-semisimple} if its $H\times H$-orbit $HgH$ is closed. For such an element, set $x=s(g)$ and
\[  G_{x}=Z_{G}(x),\qquad  H_{x}=H\cap G_{x}.   \]
The symmetric pair
\[  (G_{x},H_{x},\theta|_{G_{x}})   \]
is called a \textbf{descendant} of $(G,H,\theta)$.
\end{definition}

\subsection{Regular symmetric pairs}

\begin{definition}[{\cite[Definition~7.4.1]{aizenbud2009}}]\label{admissible}
Let $(G,H,\theta)$ be a symmetric pair. An element $g\in G(k)$ is called \textbf{admissible} if
\begin{itemize}
    \item $\operatorname{Ad}(g)$ commutes with $\theta$, and
    \item $\operatorname{Ad}(g)|_{\Gg^{\sigma}}$ is $H$-admissible in the sense of \cite[Definition~6.0.1]{aizenbud2009}.
\end{itemize}
\end{definition}

\begin{definition}[{\cite[Definition~7.4.2]{aizenbud2009}}]\label{regulardef}
A symmetric pair $(G,H,\theta)$ is called \textbf{regular} if for every admissible $g\in G(k)$ such that $\Sr^{*}(R(\Gg^{\sigma}))^{H(k)}\subset \Sr^{*}(R(\Gg^{\sigma}))^{\operatorname{Ad}(g)}$ we have
\[  \Sr^{*}(Q(\Gg^{\sigma}))^{H(k)}\subset \Sr^{*}(Q(\Gg^{\sigma}))^{\operatorname{Ad}(g)}.   \]
\end{definition}

The following theorem is the criterion of Aizenbud and Gourevitch for a symmetric pair to be a GK pair.

\begin{theorem}[{\cite[Theorem~7.4.5]{aizenbud2009}}]\label{GK-criterion}
Let $(G,H,\theta)$ be a stable symmetric pair such that all its descendants are regular. Then it is a GK pair.
\end{theorem}

We recall the conjecture of \cite{aizenbud2009} on the regularity of symmetric pairs.

\begin{conjecture}[{\cite[\S 7.5, Conjecture~4]{aizenbud2009}}]\label{regular}
Any symmetric pair is regular.
\end{conjecture}

This conjecture has been verified for many symmetric pairs; see \cite{aizenbud2009,aizenbud2010,aizenbud2013}. For symmetric pairs over the complex numbers, see \cite{rubio2019} and the recent preprint \cite{li2026}.

\subsection{Gelfand properties}

We now recall three versions of the Gelfand property. We write $\tilde{\pi}$ for the smooth contragredient of a representation $\pi$.

\begin{definition}[{\cite[Definition~8.1.2]{aizenbud2009}}]\label{Gelfand}
Let $H\subset G$ be a pair of reductive groups.
\begin{itemize}
    \item We say that $(G,H)$ satisfies \textbf{GP1} if for every irreducible admissible representation $\pi$ of $G(k)$ we have
    \[   \dim\operatorname{Hom}_{H(k)}(\pi,\Cb)\leq 1.  \]
    \item We say that $(G,H)$ satisfies \textbf{GP2} if for every irreducible admissible representation $\pi$ of $G(k)$ we have
    \[ \dim\operatorname{Hom}_{H(k)}(\pi,\Cb)\cdot \dim\operatorname{Hom}_{H(k)}(\tilde{\pi},\Cb)\leq 1.     \]
    \item We say that $(G,H)$ satisfies \textbf{GP3} if for every irreducible unitary representation $\pi$ of $G(k)$ on a Hilbert space $\Hcal$ we have
    \[ \dim\operatorname{Hom}_{H(k)}(\Hcal^{\infty},\Cb)\leq 1,   \]
    where $\Hcal^{\infty}$ is the space of smooth vectors of $\Hcal$.
\end{itemize}
\end{definition}

We have $\mathrm{GP1}\Rightarrow \mathrm{GP2}\Rightarrow \mathrm{GP3}$. The following criterion for GP2 is a version of the Gelfand--Kazhdan criterion.

\begin{proposition}[{\cite[Theorem~8.1.5]{aizenbud2009}}]\label{GP2}
Let $H\subset G$ be reductive groups, let $\tau$ be an involutive anti-automorphism of $G$, and assume that $\tau(H)=H$. Suppose that $\tau(\xi)=\xi$ for all bi-$H(k)$-invariant Schwartz distributions $\xi$ on $G(k)$. Then $(G,H)$ satisfies GP2.
\end{proposition}

\begin{proposition}[{\cite[Corollary~8.1.6]{aizenbud2009}}]\label{GP-criterion}
Any symmetric GK pair satisfies GP2.
\end{proposition}

Indeed, for a symmetric pair $(G,H,\theta)$ the map $\tau(g)=\theta(g^{-1})$ is an involutive anti-automorphism of $G$ with $\tau(H)=H$. If the pair is a GK pair then, by Definition~\ref{GK}, we have $\tau(\xi)=\xi$ for all bi-$H(k)$-invariant Schwartz distributions $\xi$ on $G(k)$, and Proposition~\ref{GP2} applies.

\section{Hyperspherical symmetric varieties}\label{sec:hyperspherical}

In this section $k$ is an algebraically closed field of characteristic $0$, and hyperspherical varieties are understood in the sense of \cite[\S 3.5.1]{ben2024}.

\begin{proposition}\label{hyperspherical}
For the symmetric pairs $(G,H)$ of Table~\ref{table}, the variety $M=T^{*}(H\backslash G)$ is hyperspherical.
\end{proposition}

\begin{proof}
Put $X=H\backslash G$ and grade $M=T^{*}X$ so that the cotangent fibers have weight two. Since $H$ is reductive, $X$ is affine, and hence $M$ is a smooth affine variety. Each $X$ is spherical, as it is symmetric, so that $M$ is coisotropic by \cite[Proposition~3.6.3]{ben2024}, applied with trivial $\mathrm{SL}_2$ and zero symplectic representation. The image of the moment map contains $0$. By the definition of a hyperspherical variety \cite[\S 3.5.1]{ben2024}, it remains to show that the stabilizer in $G$ of a generic point of $M$ is connected.

At the identity coset the cotangent fiber is $(\mathfrak g/\mathfrak h)^*$.
The trace pairing identifies it $H$-equivariantly with
$\mathfrak g^\sigma$, the $(-1)$-eigenspace of $d\theta$. The stabilizer
of a covector $\xi$ in this fiber is therefore $Z_H(\xi)$. Translating
this fiber by $G$ gives all of $T^*X$. The semisimple elements of
$\mathfrak g^\sigma$ are the $H$-translates of the elements of a Cartan
subspace, and they are dense in $\mathfrak g^\sigma$
\cite[Proposition~2.6(a)]{Levy2022}. They form a constructible set,
which therefore contains a dense open subset of $\mathfrak g^\sigma$.
Hence it suffices to show that $Z_H(\xi)$ is connected for every
semisimple $\xi\in\mathfrak g^\sigma$.

In rows $1$ and $2$, $G=\mathrm{GL}_{a+b}$ and
$H=\mathrm{GL}_a\times\mathrm{GL}_b$. The block diagonal endomorphisms
commuting with $\xi$ form a vector space. Its invertible elements are
exactly $Z_H(\xi)$ and form a nonempty open subset, hence are connected.
In row $3$, $\theta(g)=(g^*)^{-1}$, where $*$ is the adjoint for the
symplectic form $B$. Thus $\xi^*=\xi$. Its distinct eigenspaces are
mutually orthogonal and nondegenerate, so $Z_H(\xi)$ is the product of
their symplectic groups.

In row $4$, write $V=V_1\perp V_2$ for the symplectic decomposition
and let $t$ act by $+1$ on $V_1$ and $-1$ on $V_2$. In rows $8$ and
$9$, write $V=U\oplus U^*$ with its hyperbolic symmetric form and let
$t$ act by $+1$ on $U$ and $-1$ on $U^*$. In each case $\theta$
is conjugation by $t$. Thus $t\xi=-\xi t$, and $\xi$ is skew-adjoint
for the defining form $B$. Writing $V_\lambda$ for the
$\lambda$-eigenspace of $\xi$, we have $tV_\lambda=V_{-\lambda}$, and
$B$ pairs $V_\lambda$ perfectly with $V_{-\lambda}$ and trivially with
all other eigenspaces.

For $\lambda\ne0$, put $\beta_\lambda(u,v)=B(u,tv)$ on $V_\lambda$.
This form is nondegenerate and alternating. Indeed,
$B(v,tu)=-B(u,tv)$ both when $B$ is alternating and $t$ preserves $B$
(row $4$) and when $B$ is symmetric and $t$ takes $B$ to $-B$
(rows $8$ and $9$). An isometry commuting with $\xi$ and $t$ on
$V_\lambda\oplus V_{-\lambda}$ is determined by its restriction $h$
to $V_\lambda$. Conversely, each $h\in\mathrm{Sp}(V_\lambda,\beta_\lambda)$
extends by $tu\mapsto thu$. This extension preserves $B$ by the
definition of $\beta_\lambda$. Hence each unordered pair
$\{\lambda,-\lambda\}$ contributes one symplectic factor.

On $V_0=\ker\xi$, the two $t$-eigenspaces in row $4$ are orthogonal
and symplectic, giving a product of symplectic groups. In rows $8$
and $9$ they are totally isotropic and in perfect duality, giving the
factor $\mathrm{GL}(V_0\cap U)$. In these orthogonal cases every block
has determinant one, since the actions on its two paired spaces are
dual inverse to each other. The indicated factors therefore give the
full $Z_H(\xi)$. They are all connected, proving the claim.
\end{proof}

\begin{remark}\label{multiplicity}
For a quasi-affine spherical variety $X$ of a split reductive group over a $p$-adic field $k$, Sakellaridis expresses in \cite[Theorem~1.2.1]{sakellaridis2008} the multiplicity with which a generic unramified principal series occurs as a quotient of $C_c^{\infty}(X(k))$ in terms of invariants of $X$. It would be interesting to compare the condition of generic multiplicity one for unramified representations with the connectedness of generic stabilizers established in Proposition~\ref{hyperspherical}; we do not pursue this here.
\end{remark}

\section{Stability and the Gelfand property}\label{sec:gelfand}

In this section $k$ is a $p$-adic field.

\begin{proposition}\label{stability}
The split symmetric pairs $(G,H)$ of Table~\ref{table} are stable symmetric pairs over $k$.
\end{proposition}

\begin{proof}
Rows $1$ and $2$ have the form
$(\mathrm{GL}_{a+b},\mathrm{GL}_a\times\mathrm{GL}_b)$ with the block
diagonal embedding. Their stability is \cite[Corollary~7.7.4]{aizenbud2009},
where it is called goodness.

For the other rows, let $g\in G(k)$ have closed $H(k)$-double coset and put
$x=g\theta(g^{-1})$. Then $x$ is semisimple and the stabilizer of $g$ in
$H\times H$ is isomorphic over $k$ to $H_x=Z_H(x)$
\cite[Proposition~7.2.1]{aizenbud2009}. Since $G$ is connected in each
case, \cite[Corollary~7.1.5]{aizenbud2009} gives
$\sigma(g)\in H(k)gH(k)$ as soon as $H^1(k,H_x)=1$.

We will use the following elementary description of a symplectic
centralizer. Suppose a finite extension $E/k$ acts on a $k$-space $L$ by
self-adjoint operators for a nondegenerate alternating form $\beta$.
The trace pairing defines a unique $E$-valued form $\beta_E$ by
\[
  \operatorname{Tr}_{E/k}\bigl(c\,\beta_E(u,v)\bigr)=\beta(cu,v)
  \qquad(c\in E).
\]
Self-adjointness and the nondegenerate trace pairing make $\beta_E$
$E$-bilinear, alternating, and nondegenerate. Thus the $E$-linear
isometries of $\beta$ form $\operatorname{Res}_{E/k}\mathrm{Sp}(L,\beta_E)$.
This group has trivial $H^1$ over $k$ by Shapiro's lemma, since all
nondegenerate alternating forms of a given dimension over $E$ are isometric.

In row $3$, let $B$ be the symplectic form and let $*$ denote its adjoint
on $\operatorname{End}(V)$. Here $G=\mathrm{GL}(V)$,
$\theta(g)=(g^*)^{-1}$ and $H=\mathrm{Sp}(V,B)$. Thus $x=gg^*$ is
self-adjoint. Since $x$ is semisimple, $k[x]$ is a product of fields.
Its idempotents split $V$ into mutually orthogonal nondegenerate summands.
On each summand the corresponding field acts self-adjointly, so the
preceding calculation gives $H^1(k,H_x)=1$.

In row $4$, take $G=\mathrm{Sp}(V)$ with $V=V_1\perp V_2$ and let $t$
act by $+1$ on $V_1$ and $-1$ on $V_2$. In rows $8$ and $9$, write the
split group as $G=\mathrm{SO}(V)$ for $V=U\oplus U^*$ with its hyperbolic pairing, and
let $t$ act by $+1$ on $U$ and $-1$ on $U^*$. Write $B$ for the bilinear
form. Thus $t$ preserves $B$ in row $4$ and takes $B$ to $-B$ in
rows $8$ and $9$. Conjugation by $t$ fixes precisely
$\mathrm{Sp}(V_1)\times\mathrm{Sp}(V_2)$ in the first case and
$\mathrm{GL}(U)$, acting on $U^*$ by the dual of its inverse, in the second.
Thus $H_x$ is the simultaneous centralizer of $t$ and $x$ in $G$.

The identity $txt=x^{-1}$ gives two operators
\[
  a=x+x^{-1},\qquad z=x-x^{-1},\qquad z^2=a^2-4.
\]
The operator $a$ is self-adjoint and commutes with $t$, while $z$ is
skew-adjoint and anticommutes with $t$. Split $V$ orthogonally according
to the field factors of $k[a]$, which is a product of fields since $x$
is semisimple. Every element of $H_x$ preserves each summand.
On a summand with $a=\pm2$, semisimplicity gives $x=\pm1$ with the same
sign. In row $4$ the two $t$-eigenspaces there are orthogonal symplectic
spaces, giving a product of symplectic groups. In rows $8$ and $9$ they
are totally isotropic and in perfect duality, giving a general linear group.

On any remaining summand $W$, let $E=k[a|_W]$ and let $L$ be the $+1$
eigenspace of $t$ in $W$. The map $z$ is invertible, so
$W=L\oplus zL$. A map commuting with $a,t,z$ is determined by its
$E$-linear restriction $h$ to $L$, with extension $zv\mapsto z h(v)$.
Conversely this extension commutes with $z$ because $z^2=a^2-4\in E$,
and hence commutes with $x=(a+z)/2$. It remains to impose the isometry
condition. In row $4$ the sum is orthogonal and
$B(zu,zv)=-B(u,(a^2-4)v)$, so the condition is exactly that $h$ preserve
the nondegenerate alternating form $B|_L$. In rows $8$ and $9$ the two
summands are totally isotropic and paired perfectly. The condition is
therefore that $h$ preserve $\beta(u,v)=B(u,zv)$ on $L$. This form is
nondegenerate and alternating by skew-adjointness of $z$. The resulting
isometry of $W$ has determinant one because its actions on the two
summands are dual inverse to one another.

In each case $E$ acts self-adjointly for the indicated alternating form.
The trace calculation therefore gives trivial $H^1$ for the factor on
$W$. The factors at $a=\pm2$ also have trivial $H^1$, by the same
classification of alternating forms and by Hilbert's Theorem~90 for
general linear groups. Taking their product gives $H^1(k,H_x)=1$,
which proves stability.
\end{proof}

\begin{theorem}\label{table-GP2}
Assume Conjecture~\ref{regular}. The pairs of Table~\ref{table} satisfy GP2 over $k$.
\end{theorem}

\begin{proof}
Proposition~\ref{stability} gives stability, and Conjecture~\ref{regular} gives
regularity of every descendant. Theorem~\ref{GK-criterion} then gives
the GK property, so Proposition~\ref{GP-criterion} gives GP2.
\end{proof}

\begin{theorem}\label{table-GP1}
Assume Conjecture~\ref{regular}. The pairs of Table~\ref{table} satisfy GP1 over $k$.
\end{theorem}

\begin{proof}
In each case choose a dualizing automorphism $\alpha$ of $G(k)$
preserving $H(k)$. In rows $1$--$3$, take inverse transpose in the
standard bases. In row $4$, take conjugation by the direct sum of
anti-symplectic involutions of the two blocks. In rows $8$ and $9$, take
conjugation by the isometry interchanging a basis of $U$ with its dual
basis in $U^*$. It normalizes $\mathrm{GL}(U)$ and has determinant
$(-1)^{\dim U}$. For these choices the contragredient formula for
classical groups gives $\tilde\pi\simeq\pi\circ\alpha$ for every
irreducible admissible $\pi$ \cite[\S\S 2.1, 2.3 and 3.1]{sun2011}.
Since $\alpha(H(k))=H(k)$, the two dimensions in GP2 are equal.
Theorem~\ref{table-GP2} bounds their square by one, proving GP1.
\end{proof}

\begin{remark}\label{known}
As recalled in the introduction, the conclusion of Theorem~\ref{table-GP1} is known without assuming Conjecture~\ref{regular} for rows $1$ and $2$ \cite{jacquet1996,aizenbud2009}, for row $3$ \cite{heumos1990}, and for row $4$ with $a=b\le 2$ \cite{zhang2010}.
\end{remark}

\section*{Declaration of generative AI use}

This paper was initially written by the author. OpenAI Astra and Claude Fable 5.2 were used to polish the paper, to check the references, and to revise the exposition and the \LaTeX{} source.

\bibliographystyle{alpha}
\bibliography{reference}

\end{document}